\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.02in,headheight=15pt,headsep=18pt,footskip=30pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs,fancyhdr,xcolor}
\definecolor{deep}{HTML}{162F47}
\definecolor{sea}{HTML}{08645F}
\usepackage[colorlinks=true,urlcolor=sea,citecolor=sea,linkcolor=sea,
 pdfauthor={Joshua Wicoff},pdftitle={Opposite simplex cones fail to minimize bilinear Gaussian agreement},
 pdfsubject={A counterexample for three or more labels and sharp three-label exponential rates in fixed dimension},
 pdfkeywords={Gaussian noise stability, bilinear standard simplex conjecture, Gaussian isoperimetry}]{hyperref}
\input{glyphtounicode}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{integraldisplay}{222B}
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{tfm:msbm10/P}{2119}
\pdfglyphtounicode{tfm:msbm10/R}{211D}
\pdfglyphtounicode{tfm:msbm10/Z}{2124}
\fancypagestyle{opening}{\fancyhead{}}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Prob}{\mathbb P}

\newcommand{\eqt}{\mathrm{eq}}
\newcommand{\mat}{\mathrm{match}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\head}[1]{\section{\texorpdfstring{\color{deep}\sffamily #1}{#1}}}
\newcommand{\lead}[1]{\par\smallskip\noindent{\bfseries\color{sea}#1}\enspace}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\begin{document}
\thispagestyle{opening}
\noindent{\small\color{sea}\sffamily\bfseries PROBABILITY\quad / \quad GAUSSIAN NOISE STABILITY}\par
\vspace{8pt}
\noindent{\LARGE\bfseries\color{deep}Opposite simplex cones fail to minimize\\[3pt]
bilinear Gaussian agreement\par}
\vspace{6pt}
\noindent\textbf{Joshua Wicoff}\quad Independent Researcher\quad
\href{https://orcid.org/0009-0004-8884-2305}{\small 0009-0004-8884-2305}\par
\medskip
\noindent\textbf{Abstract.}
Two observers label correlated Gaussian vectors using separate partitions with the same label probabilities. For any fixed number of labels $m\ge3$, equal-mass partitions using one coordinate yield less agreement than opposite regular simplex cones when the correlation is sufficiently close to one. In fixed dimension they beat every reflected pair. The negative-correlation part of the original Standard Simplex Conjecture compares only reflected pairs, so it remains outside this result. For three labels we determine the exact exponential rates of the least possible agreement probability under equal thirds and under freely chosen matching masses. The rates differ. The proof converts six possible local label pairs into integer levels and bounds their spacing by Gaussian isoperimetry.

\head{Two minimization problems}
Let $X,Y$ be jointly Gaussian in $\R^n$ with standard Gaussian marginals $\gamma=\gamma_n$ and cross-covariance $\rho I_n$, where $0<\rho<1$. For measurable labeled partitions $A,B$ into $m$ cells, write $A(x)$ for the label at $x$ and put
\[
 Q_\rho(A,B)=\Prob\{A(X)=B(Y)\}
   =\sum_{i=1}^m\Prob\{X\in A_i,\ Y\in B_i\}.
\]
For $m=3$ let $M_{\eqt}$ and $M_{\mat}$ denote the infima of $Q_\rho$ with
\[
 \gamma(A_i)=\gamma(B_i)=1/3
 \qquad\text{and}\qquad
 \gamma(A_i)=\gamma(B_i)\quad(i=1,2,3),
\]
respectively. In the second problem the common vector can depend on $\rho$.
Write $\Phi$ for the standard normal distribution function.

\begin{theorem}\label{rate}
For each fixed $n\ge1$ and $s\in\{\eqt,\mat\}$,
\[
 \lim_{\rho\uparrow1}-(1-\rho)\log M_s(\rho)=d_s^2/4,
\]
where $d_s$ is the unique positive solution of the corresponding equation
\begin{align*}
 \Phi(d_{\eqt}/2)+\Phi(3d_{\eqt}/2)&=4/3,\\
 \Phi(d_{\mat}/2)+2\Phi(3d_{\mat}/2)+\Phi(5d_{\mat}/2)&=3.
\end{align*}
The limits are approximately $0.04869212$ and $0.05637757$, respectively. The second limit holds also for matching covers with the summed objective of Section~\ref{separation}.
\end{theorem}
\noindent The left sides of the root equations increase continuously from $1$ to $2$ and from $2$ to $4$. The theorem concerns the leading logarithmic term. It does not identify the optimizer at each correlation.

\newpage
\linespread{1.09}\selectfont
\head{A strict comparison near correlation one}
For $n\ge m-1$ let $S$ assign $x$ the index maximizing $\langle x,z_i\rangle$ for the vertices $z_i$ of a centered regular simplex. Break ties measurably. Write $-A$ for the partition with $(-A)_i=-A_i$. The proposed opposite cones are $(S,-S)$.

\begin{theorem}\label{compare}
For $m\ge3$, in every $n\ge1$ there are two equipartitions satisfying
\begin{equation}\label{up}
 Q_\rho(A,B)\le 2\exp\!\left(-\frac{\pi(1/2-1/m)^2}{2(1-\rho)}\right).
\end{equation}
Every partition $C$ into $m$ cells, of any masses, satisfies
\begin{equation}\label{lo}
 Q_\rho(C,-C)\ge \frac1m\left(\frac{1-\rho}{1+\rho}\right)^{n/2}.
\end{equation}
Thus for fixed $m,n$ the pair in \eqref{up} beats every reflected pair sufficiently near one. For the simplex alone the threshold can be chosen independently of $n\ge m-1$.
\end{theorem}
\begin{proof}
Divide $[0,1)$ into $m$ consecutive half-open intervals of length $1/m$.
Use the bin of $\Phi(X_1)$ and the bin of $(\Phi(Y_1)+1/2)\bmod 1$.
Both inputs to the bins are uniform. If the bins agree, the unshifted points on the unit circle are at circular distance at least $1/2-1/m$. Their usual distance is at least as large. Since $\Phi'\le1/\sqrt{2\pi}$, agreement forces
$|X_1-Y_1|\ge\sqrt{2\pi}(1/2-1/m)$. The difference is centered Gaussian with variance $2(1-\rho)$, so the Gaussian tail bound gives \eqref{up}.

For \eqref{lo}, compare the joint density of $(X,-Y)$ to that of two independent $N(0,(1-\rho)I_n)$ vectors. The joint covariance has eigenvalues $1\pm\rho$, each $n$ times. Its inverse is at most $(1-\rho)^{-1}I_{2n}$ in quadratic form order. Thus the density ratio is bounded below by the ratio of normalizing constants, $((1-\rho)/(1+\rho))^{n/2}$. Under the product law agreement has probability $\sum_i p_i^2\ge 1/m$, with $p_i$ the rescaled cell masses. Exponential decay beats every fixed power. For $S$, project onto the $(m-1)$-dimensional span of its vertices before applying \eqref{lo}.
\end{proof}

\lead{The half-turn.} In quantile coordinates this is the two-piece cyclic transport in Colombo, De Pascale and Di Marino \cite[Eq.~(1.8) in the preprint]{CDM}. Here the shift is followed by binning, which preserves the required label probabilities and forces a gap for a cross-match.

\lead{Example.} For three labels at $\rho=999/1000$, \eqref{up} is $2e^{-1000\pi/72}<10^{-18}$. The opposite cones give at least $1/5997$ in every dimension $n\ge2$.

\lead{The distinction.} At negative correlation $-\rho$, applying a single partition $C$ to both observations gives exactly $Q_\rho(C,-C)$. Isaksson and Mossel \cite[Conjecture 1.4(ii)]{IM} compare these reflected competitors with one another. Our construction uses the freedom to choose a different second partition. Section~\ref{context} details the relation to the two bilinear formulations.

\newpage
\head{Seven intervals attaining the rates}
Write $ij$ for the pair of labels $(A(x),B(x))$ at a common point $x$. A cross-match between $ij$ and $kl$ means that $i=l$ or $j=k$. Among the six off-diagonal pairs, two states admit no cross-match exactly when they coincide or are neighbors on the cycle
\begin{equation}\label{cycle}
 12\ \longleftrightarrow\ 13\ \longleftrightarrow\ 23\
 \longleftrightarrow\ 21\ \longleftrightarrow\ 31\
 \longleftrightarrow\ 32\ \longleftrightarrow\ 12 .
\end{equation}
Indeed, starting from $12$ only $12,13,32$ avoid a cross-match, and one may permute the labels. Index the six states from $0$ to $5$ in the displayed order.

Take $d>0$ and $c\ge 5d/2$. On the first coordinate place cuts at
\[
 -c,\quad -3d/2,\quad -d/2,\quad d/2,\quad 3d/2,\quad c.
\]
Give each interval its level modulo six. Endpoints may go to the interval on their right. Set $a=\Phi(d/2)$, $b=\Phi(3d/2)$, $h=\Phi(c)$. Under the standard normal law the result is
\begin{center}
\begin{tabular}{@{}lccccccc@{}}
\toprule
Level & $-3$ & $-2$ & $-1$ & $0$ & $1$ & $2$ & $3$\\
\midrule
Pair & $21$ & $31$ & $32$ & $12$ & $13$ & $23$ & $21$\\
Mass & $1-h$ & $h-b$ & $b-a$ & $2a-1$ & $b-a$ & $h-b$ & $1-h$\\
\bottomrule
\end{tabular}
\end{center}
For $A$ the mass vector is $(a+b-1,\,2-b-h,\,h-a)$, and for $B$ its first two entries are exchanged. Hence matching requires $a+2b+h=3$.

\lead{Free matching masses.}
Take $d=d_{\mat}$ and $c=5d/2$. Then the required equation is the second one in Theorem~\ref{rate}. The common masses are approximately $(0.355708,0.355708,0.288583)$.

\lead{Equal thirds.}
Take $d=d_{\eqt}$ and set $h=b+2a-1=a+1/3$ since $a+b=4/3$.
We have $a<2/3$ because $b>a$, so $c=\Phi^{-1}(h)$ is finite. The interval $[-d/2,d/2]$ has more Gaussian mass than $[3d/2,5d/2]$ of the same length. Thus $h=b+(2a-1)>\Phi(5d/2)$, as required. All three entries equal $1/3$. This strict inequality also gives $d_{\eqt}<d_{\mat}$ by evaluating the second root equation at $d_{\eqt}$.

\lead{The cost of agreement.}
Agreement between the two observations requires levels differing by at least two. An intervening interval has width at least $d$, so
\begin{equation}\label{construct}
 M_s(\rho)\le\Prob\{|X_1-Y_1|\ge d_s\}
 \le 2\exp\!\left(-\frac{d_s^2}{4(1-\rho)}\right).
\end{equation}
This gives the lower bound on the limiting exponent. The reverse bound must allow partitions in all $n$ coordinates that vary with $\rho$.

\newpage
\head{From vanishing agreement to separated supports}\label{separation}
The relation between short-time transition probabilities and separation for fixed sets is classical. See, for example, Hino and Ram\'irez \cite{HR}. Here the cells can change with $\rho$. The next lemma takes limits of their densities before imposing separation.

We prove the reverse bound even for a relaxation of the matching problem.
Allow measurable \emph{covers} on each side, with overlaps, and keep the corresponding masses equal. Use the \emph{sum} defining $Q_\rho$, counting each matching label. For equal thirds a cover is already a partition up to null sets.

\begin{lemma}\label{separate}
Suppose along $\rho_k\uparrow1$ a sequence of admissible pairs has
$Q_{\rho_k}\le \exp(-r^2/[4(1-\rho_k)])$ for a fixed $r>0$.
There are functions $0\le f_i,g_i\le1$ with
\[
 \sum_i f_i\ge1,\quad\sum_i g_i\ge1\quad\text{a.e.},\qquad
 \int f_i\,d\gamma=\int g_i\,d\gamma=p_i ,
\]
where $p_i=1/3$ in the equal case. The closed supports $F_i=\supp(f_i\gamma)$ and $G_i=\supp(g_i\gamma)$ cover $\R^n$ on each side and satisfy $\dist(F_i,G_i)\ge r$ for every $i$, with distance to the empty set infinite.
\end{lemma}
\begin{proof}
Pass simultaneously to weak $L^2(\gamma)$ limits of the six indicators. Testing against indicators of measurable sets gives the stated bounds and masses. Since each summed measure dominates $\gamma$ and there are only finitely many closed supports, their union on each side is all of $\R^n$.

If $x\in F_i$, $y\in G_i$ have distance less than $r$, take bounded open balls about them with all cross-distances bounded by $r'<r$. Each corresponding restricted mass stays bounded below by a positive constant by weak $L^2$ convergence. The density of $(X,Y)$ relative to $\gamma\otimes\gamma$ at $(u,v)$ is
\[
 (1-\rho^2)^{-n/2}
 \exp\!\left(\frac{|u|^2+|v|^2}{2}
 -\frac{|u+v|^2}{4(1+\rho)}
 -\frac{|u-v|^2}{4(1-\rho)}\right).
\]
On the product of the balls this is at least a fixed positive constant times $\exp(-(r')^2/[4(1-\rho)])$. Integrating on the corresponding cells in these balls contradicts the assumed upper bound as $k\to\infty$.
\end{proof}

\lead{Available states.}
At $x$ call $ij$ available if $x\in F_i\cap G_j$. Each point admits at least one state. Separation forbids $ii$ and forbids a cross-match between \emph{any} choices at two points less than $r$ apart. Thus all states available in a set of diameter below $r$ lie on a single edge of \eqref{cycle}, since the cycle has no triangles.

\lead{Why limits suffice.}
For each fixed $\rho$, even the relaxed infimum is positive. Some label has mass at least $1/3$ on both sides. In a fixed closed ball of Gaussian mass above $5/6$ that label has mass at least $1/6$ on each side. The density ratio above has a positive minimum on the product of the ball with itself. Consequently one may choose pairs within a factor two of the infimum without assuming it is attained.

\newpage
\head{Lifting six states to integer levels}
The obstruction to a larger gap is one-dimensional even when the sets defining the partitions are irregular. We first show that the cyclic indexing can be unwrapped consistently in space.

\begin{lemma}\label{lift}
Each available state at each point can be assigned a Borel integer level congruent to its index modulo six. Any two assigned levels at points at distance less than $r$ differ by at most one, including choices at the same point.
\end{lemma}
\begin{proof}
For states available at nearby points use the unique increment in $\{-1,0,1\}$ congruent to the difference of their indices. Around every triangle of diameter below $r$ these increments sum to zero. Indeed their sum is a multiple of six of absolute value at most three.

Choose the least indexed available state as reference at each point. This is a Borel choice because availability sets are closed. Fix an initial level at the origin for its reference state. Transport it along a polygonal path with steps shorter than $r$ by adding the reference increments. Subdividing a step preserves its increment by the triangle identity.

Every closed path of such steps has total increment zero. Join its successive edges to a common point to form a fan of triangles, possibly degenerate or overlapping. Subdivide each triangle by the same sufficiently fine barycentric grid so that all small triangles have diameter below $r$. Paired internal edges cancel with opposite orientations, and boundary subdivision leaves the sum unchanged. This proves path independence.

For measurability, on each ball of integer radius $k\ge1$ take straight segments from zero divided into $N_k$ equal steps with $N_k>k/r$ fixed. The resulting finite sum is Borel there. To include a different state at an endpoint, add the increment from its reference state at the same point. The triangle identity, applied at both endpoints, identifies the difference for any two nearby choices with their direct increment.
\end{proof}

\lead{Assigning probabilities.}
Sample a point with law $\gamma$. Use Borel versions of the densities. Conditional on that point, select the two labels independently with probabilities $f_i/\sum_j f_j$ and $g_i/\sum_j g_j$. These choices are available almost surely since each density vanishes almost everywhere off its support. Ignore the exceptional null set. Let $L$ denote the integer level of the selected pair. On either side the probability of selecting $i$ is \emph{at most} $p_i$, since the denominator is at least one. In the cover case the selected marginals need not be equal.

For any subset $D\subseteq\Z$, let $E(D)$ be the points where some available level belongs to $D$. These sets are Borel by the lemma and the finite number of states. We will use both
\[
 \gamma(E(D))\ge\Prob(L\in D)
 \quad\text{and}\quad
 \dist(E(D),E(D'))\ge r
 \quad\text{if }\ |j-k|\ge2\ \text{for all }j\in D,\ k\in D'.
\]

\newpage
\head{The sharp bound on separation}
Use $E_{\le j}=E(\{k:k\le j\})$ and similarly for $E_{\ge j}$. For Borel sets $U,V$ at distance at least $r$, Gaussian isoperimetry \cite[Theorem 6.4]{L} gives
\begin{equation}\label{iso}
 \gamma(V)\le 1-\Phi\big(\Phi^{-1}(\gamma(U))+r\big).
\end{equation}
Indeed open neighborhoods of $U$ of radius less than $r$ miss $V$. Let the radius increase to $r$. Quantiles of zero and one are interpreted as infinite endpoints.

Set $t_j=\Phi^{-1}(\Prob(L\le j))$. Apply \eqref{iso} to $E_{\le j-1}$ and $E_{\ge j+1}$ to get
\[
 1-\Phi(t_j)\le \gamma(E_{\ge j+1})\le 1-\Phi(t_{j-1}+r).
\]
Thus $t_j\ge t_{j-1}+r$. Shift the integer labeling so a median is level zero. Reverse the order if needed so $t_{-1}=-a$, $t_0=b$ with $a\ge b\ge0$. Reversal exchanges the two offsets, and $a+b\ge r$.

\lead{Central levels.}
Let $x=\min(b,r/2)$. Then $a\ge r-x$ and $b\ge x$. It follows that
\begin{equation}\label{cent}
 \Prob(L\in\{0,1\})=\Phi(t_1)-\Phi(-a)
 \ge\Phi(r+x)+\Phi(r-x)-1 .
\end{equation}
The two states at residues $0,1$ share one label $i$ on one side. Thus this probability is at most $p_i$, in particular at most $1/3$ in the equal case.

\lead{Opposite levels.}
Transposition of a state adds three modulo six in \eqref{cycle}, even after shifting or reversing. Thus the states with label $i$ on the other side have residues $3,4$. Their availability set is contained in $E_{\le-2}\cup E_{\ge3}$. It contains the entire opposite support of label $i$ since some state is available on the first side at every point. That support has measure at least $p_i$ since its density is at most one. Applying \eqref{iso} first with $U=E_{\ge0}$ and then with $U=E_{\le1}$ yields
\begin{align*}
 p_i&\le\gamma(E_{\le-2})+\gamma(E_{\ge3})\\
 &\le 1-\Phi(a+r)+1-\Phi(t_1+r)\\
 &\le 2-\Phi(2r-x)-\Phi(2r+x).
\end{align*}
This use of availability avoids assuming that normalization preserves the masses of a cover.

\lead{Conclusion.}
For $y=r,2r$, the sum $\Phi(y+x)+\Phi(y-x)$ decreases on $[0,r/2]$ by differentiation. Substitute $x=r/2$ in the lower bound \eqref{cent} and in the upper bound just obtained. Comparison with $1/3$ gives $r\le d_{\eqt}$ for equal thirds, and comparison with the opposite bound gives $r\le d_{\mat}$ for matching masses.

\medskip
\noindent\textbf{Proof of Theorem~\ref{rate}.}
If the upper limit of $-(1-\rho)\log M_s(\rho)$ exceeded $d_s^2/4$, choose $r>d_s$ with $r^2/4$ strictly below that upper limit. Along a sequence approaching one, the exponent then exceeds $r^2/4$ by a fixed positive amount. Choosing pairs within a factor two costs at most $(1-\rho)\log 2$ in the exponent. Lemma~\ref{separate} therefore applies after discarding finitely many terms, contrary to the separation bound. Equation~\eqref{construct} gives the other direction, also for covers.\hfill$\square$

\newpage
\linespread{1}\selectfont
\head{Relation to the simplex conjectures}\label{context}
Heilman and Tarter \cite[Problem 7.1, p.~23]{HT} prescribe a common mass vector. At equal masses the text following Conjecture 7.2 sets the translation to zero. Heilman \cite[Problem 7.1, p.~21]{H} requires matching masses without fixing the vector. The latter statement uses unions and matching measures, which motivates treating covers as well. In both settings the strict comparison in Theorem~\ref{compare} rules out the proposed centered opposite cones near one.

Both statements headed Conjecture 7.2 refer to earlier problems, respectively 1.5 and 1.10, involving a single partition. Our counterexample concerns the bilinear reading with the adjacent Problem 7.1 in each paper. Heilman \cite[Eq.~(53)]{Later} uses a matched-pair comparison for three labels at positive correlations up to $1/2$. Our result near one is compatible with that range. For $n+1$ cells in $\R^n$ with \emph{unequal} prescribed masses, the negative-correlation comparison of Heilman, Mossel and Neeman \cite[Theorem 2.6, (2)]{HMN} already gives improvements over shifted flat partitions by reflection.

\lead{Attainment for partitions.}
For completeness, relax the two indicator vectors to functions into the probability simplex, keeping the mass constraints. The feasible pairs form a weakly compact set in $L^2(\gamma)^{2m}$. The density ratio in Lemma~\ref{separate} is square integrable for fixed $\rho<1$ since the largest joint covariance eigenvalue is $1+\rho<2$. The associated compact operator makes the bilinear objective weakly continuous on this bounded set. At a minimum, freeze the masses and one side. The linear objective has an extreme minimizer on the other side by the Krein--Milman theorem. Such a minimizer is integral. Otherwise two coordinates exceed some $\delta>0$ on a set of positive measure. Split it into equal halves and transfer $\delta$ between the coordinates in opposite directions on the halves. Reversing the transfers gives a second feasible point with the original as midpoint. Repeat on the remaining side.

\lead{Contributions.}
Joshua Wicoff directed the research and chose this problem for development. OpenAI GPT systems conducted the literature search, developed the constructions and proofs, drafted the manuscript and carried out computational and internal adversarial checks.

\end{document}